\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,geometry,xcolor,fancyhdr,booktabs,graphicx,hyperref}
\definecolor{ink}{RGB}{22,54,74}
\definecolor{accent}{RGB}{0,100,105}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Project initiated by boring. AI-generated manuscript using OpenAI Codex},pdfsubject={Mathematics preprint initiated by boring},
 pdftitle={Gray codes and the Smith form of Rueppel Hankel matrices}}
\fancypagestyle{opening}{\fancyhead{}}
\newtheoremstyle{rn}{7pt}{6pt}{\itshape}{}{\color{ink}\bfseries}{.}{.55em}{}
\theoremstyle{rn}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\Id}{I}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\eqv}{\;\sim\;}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\snf}{\operatorname{SNF}}
\newcommand{\G}{\mathcal G}
\newcommand{\A}{\mathcal A}
\newcommand{\block}[1]{\begin{pmatrix}#1\end{pmatrix}}
\newcommand{\sect}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\oeis}[1]{\href{https://oeis.org/#1}{#1}}
\begin{document}
\thispagestyle{opening}
\noindent{\small\color{accent}\textsc{Combinatorics \enspace / \enspace Integer matrices}}\par
\vspace{4pt}
\noindent{\color{ink}\LARGE\bfseries Gray codes and the Smith form of\\[3pt] Rueppel Hankel matrices\par}
\vspace{6pt}
\noindent{\color{ink}\textbf{boring} (project initiator)\quad
   \textbar\quad AI-generated with OpenAI Codex}\par
\vspace{3pt}
\noindent{\color{accent}\rule{\linewidth}{0.65pt}}
\begin{quote}\small
\textbf{Abstract.}
The restriction of the inverse of a shifted, weighted Rueppel Hankel matrix to
power-of-two indices is diagonal. Its nonzero positions are exactly the set bits
of the binary reflected Gray code of the matrix size. This gives a reduction for
arbitrary perturbations on those indices and a cyclic cokernel for a family of
Hankel matrices. We apply the result to a discrepancy in Barry's Conjecture~17.
The printed series fails at the first nontrivial test. Deleting one factor gives
a series consistent with the displayed data, for which we determine every Smith
factor. We also characterize the weighted Rueppel series by a scalar sequence
of inverse quadratic forms.
\end{quote}

\sect{A discrepancy and a proposed correction}
For $f(z)=\sum_{j\ge0}f_jz^j$, set $H_m(f)=(f_{i+j})_{0\le i,j<m}$ and
$h_k(f)=\det H_{k+1}(f)$. An empty determinant is $1$.
Write $r(z)=\sum_{j\ge0}z^{2^j-1}$. Barry \cite[p.~9, Conj.~17]{Barry}
predicts $\sqrt{|h_{2n}|}=\oeis{A088748}(n)$ for the printed expression
\begin{equation}\label{eq:bad}
 F_{\rm pr}(x)=\frac{1-(x^2-x)r(x^2)(x-x^2)}{1-x^2r(x^2)}
       =1+2x^2-2x^3+5x^4+O(x^5).
\end{equation}
In particular,
\[
 h_2(F_{\rm pr})=\det\block{1&0&2\\0&2&-2\\2&-2&5}=-2,
 \qquad \oeis{A088748}(1)^2=4.
\]
This disproves the printed assertion. Removing the final factor $x-x^2$
in the numerator gives
\begin{equation}\label{eq:good}
 F(x)=1+x\,\frac{r(x^2)}{1-x^2r(x^2)}
     =1+x+2x^3+3x^5+6x^7+10x^9+\cdots .
\end{equation}
This agrees through degree $20$ with the list preceding the conjecture.
The same deletion repairs the adjacent Catalan identity, since
$C=1+zC^2$ gives $C/(1-zC)=C^2$. We treat \eqref{eq:good} as a proposed
emendation. The following result concerns this series.

\begin{thm}\label{t:main}
Let $g(n)$ count the ones of $n\mathbin{\mathrm{xor}}\lfloor n/2\rfloor$.
For all $n\ge0$,
\[
 \snf H_{2n+1}(F)=\diag(\Id_{2n},(1+g(n))^2),\qquad
 h_{2n}(F)=(-1)^n(1+g(n))^2.
\]
For $n\ge1$, $H_{2n}(F)$ is unimodular and $h_{2n-1}(F)=(-1)^n$.
\end{thm}
The integer $1+g(n)$ equals \oeis{A088748}$(n)$. For instance, $n=2$ has
Gray word $11$, giving $h_4=9$. The Smith form distinguishes between
two possible groups of this order. It gives a cyclic cokernel of order
$9$, with a one-dimensional kernel after reduction modulo $3$.
\newpage
\sect{The inverse on power-of-two indices}
All rings below are nonzero and commutative with identity. A unit is an invertible element.
For units $a_0=1,a_1,a_2,\ldots$ of a ring $K$, write
\[
 R(z)=\sum_{j\ge0}a_j z^{2^j-1},\quad R_i=[z^i]R(z),\quad
 M_n(R)=(R_{i+j+1})_{0\le i,j<n},\quad v_n(R)=(R_i)_{0\le i<n}
\]
with $v_n$ a column. We use one-based positions $p,q$ in $M_n$ when studying
its support. Then $(M_n)_{pq}=a_j$ if $p+q=2^j$, and is zero otherwise.

Bacher \cite{Bacher} studied the paperfolding structure of these series.
Cigler \cite[\S\S3--4]{Cigler} treated shifted and weighted determinants
using the permutation expansion. We need a submatrix of the inverse.
The proof below also gives the required invertibility.

\begin{lem}\label{l:corner}
For $U(z)=\sum_{j\ge0}u_jz^{2^j-1}$ with all $u_j$ units,
$H_m(U)$ is invertible. For $m>0$ its inverse has upper left entry $0$
if $m$ is even and $u_0^{-1}$ if $m$ is odd.
\end{lem}
\begin{proof}
Set $V(z)=\sum_{j\ge0}u_{j+1}z^{2^j-1}$, so $U=u_0+zV(z^2)$.
Order the indices $0,\ldots,m-1$ by parity, even first. The only nonzero
entry inside either diagonal block is $u_0$ at the origin.
For $m=2s$ the cross block is $H_s(V)$. For $m=2s+1$ it has $s+1$ rows,
and deleting its first row gives $M_s(V)$. Expanding by the two blocks yields
\begin{equation}\label{eq:parity}
 \det H_{2s}(U)=(-1)^s\det H_s(V)^2,\qquad
 \det H_{2s+1}(U)=(-1)^su_0\det M_s(V)^2 .
\end{equation}
Indeed in odd size the larger group must use the corner, while in even
size all rows cross. For $s\ge1$ the shifted matrix $M_s(V)$ splits as
described just below into ordinary Hankel blocks of sizes at most $s$.
Thus induction on $m$, simultaneously for all weight lists, proves
invertibility from the empty case. The corner cofactor is the coefficient of
$u_0$ in the determinant, giving the stated inverse entry.
\end{proof}

\noindent\textbf{The splitting used in the induction.}
Group $1\le p\le n$ by $j=\nu_2(p)$, the exponent of $2$ in $p$.
Two distinct valuations give a sum with an odd factor greater than one.
For $p=2^j(2i+1)$ and $q=2^j(2k+1)$ we have $p+q=2^{j+1}(i+k+1)$.
Consequently the block for $j$ is
\begin{equation}\label{eq:split}
 H_{m_j}\left(\sum_{\ell\ge0}a_{j+1+\ell}z^{2^\ell-1}\right),\qquad
 m_j=\left\lfloor\frac n{2^j}\right\rfloor-
       \left\lfloor\frac n{2^{j+1}}\right\rfloor .
\end{equation}
The argument is independent of $a_0$ and uses no invertibility. In each
nonempty block the first position is $p=2^j$.

\medskip
\noindent\textbf{Example.}
For $n=5$, the groups in order are $(1,3,5)$, $(2)$ and $(4)$.
In that order the shifted matrix has the form
\[
 M_5(R)\ \longmapsto\
 \block{a_1&a_2&0\\a_2&0&a_3\\0&a_3&0}
 \oplus [a_2]\oplus[a_3].
\]
Each block has odd size, so the three inverse entries at the distinguished
positions are $a_1^{-1},a_2^{-1},a_3^{-1}$.
\newpage
\sect{Perturbations and the Gray code}
Write $n=\sum_{j\ge0}b_j2^j$ with $b_j\in\{0,1\}$ and let
$\gamma_j(n)=b_j\mathbin{\mathrm{xor}}b_{j+1}$. Put
$\G(n)=\{j:\gamma_j(n)=1\}$, so $g(n)=|\G(n)|$. For $n>0$, set
$J=\{j:2^j\le n\}$ and let $E$ have columns $e_{2^j}$, $j\in J$,
in increasing order, using one-based coordinates. We write $A\eqv B$ if
invertible left and right multipliers carry $A$ to $B$ over $K$.

\begin{thm}\label{t:compress}
The matrix $M=M_n(R)$ is invertible and
\begin{equation}\label{eq:compress}
 E\tr M^{-1}E=\diag_{j\in J}\bigl(\gamma_j(n)/a_{j+1}\bigr).
\end{equation}
For every square matrix $B$ indexed by $J$, with $G=\G(n)$, we have
\begin{equation}\label{eq:perturb}
 M+EBE\tr\eqv
 \Id_{n-|G|}\oplus\left(\diag_{j\in G}(a_{j+1})+B_{G,G}\right).
\end{equation}
\end{thm}
\begin{proof}
In \eqref{eq:split}, $m_j=b_j+\lfloor n/2^{j+1}\rfloor$ has parity
$\gamma_j(n)$. Apply Lemma~\ref{l:corner} separately to each block.
This proves \eqref{eq:compress}, including the vanishing off the diagonal.

Let $D=E\tr M^{-1}E$. Extend $E$ to a permutation matrix $[E\ E']$ and
put $P=M^{-1}[E\ E']$. Left multiplication by $M^{-1}$ followed by
conjugation by $P$ gives
\[
 P^{-1} M^{-1}(M+EBE\tr)P
   =\block{\Id+BD&BE\tr M^{-1}E'\\0&\Id}.
\]
Row operations clear the upper right block. In $\Id+BD$ each column outside
$G$ is a coordinate vector. Clear the corresponding rows and retain the
block $\Id+B_{G,G}D_{G,G}$. Multiplying its columns by $a_{j+1}$ gives
\eqref{eq:perturb}.
\end{proof}

Since $v=v_n(R)=E(a_j)_{j\in J}$ with the weights in a column, we obtain
\begin{equation}\label{eq:q}
 Q_n(R):=v\tr M^{-1}v=\sum_{j\in\G(n)}w_j,\qquad
 w_j=\frac{a_j^2}{a_{j+1}},\qquad Q_0=0.
\end{equation}
For example, $n=13$ has binary expansion $1101$ and Gray word $1011$.
The block sizes are $7,3,2,1$, giving $Q_{13}=w_0+w_1+w_3$.

For $R=r$ all weights equal $1$, so $Q_n=g(n)$. This counts the runs of
the binary expansion, with the empty word at zero. Thus $1+g(n)$ is
\oeis{A088748} by \cite[Thm.~2]{AHS}. The connection with the earlier
determinant in \cite[Thm.~22]{AHS} is explicit. Taking the Schur complement
of $-M$ in $H_{n+1}(1-zR)$ gives
\[
 \det H_{n+1}(1-zR)=(-1)^n\det M\,(1+Q_n(R)).
\]
For $R=r$, Theorem~\ref{t:snf} below gives
$h_{2n}(F)=(-1)^n\det H_{n+1}(1-zr)^2$. Thus \cite[Thm.~22]{AHS}
already supplies the absolute value once this identity is in hand.
The matrix reduction also determines the individual invariant factors.

\medskip
\noindent\textbf{A consequence for finite rings.}
For any finite $K$, the number of solutions of $(M+EBE\tr)x=0$ equals
the kernel size of the $g(n)$-by-$g(n)$ matrix in \eqref{eq:perturb}.
For $n=2^k-1$ only the bit $k-1$ survives, so even a perturbation on all
$k$ distinguished positions reduces to a single entry ($k\ge1$).
\newpage
\sect{Reduction to a single scalar}
The next step works for any series $f$ with $f_0=1$. Keep the notation
$M=M_n(f)$, $v=v_n(f)$ and $Q_n=v\tr M^{-1}v$ when $M$ is invertible.
For $\lambda,c\in K$ define
\[
 B(z)=\frac{f(z)}{1-\lambda zf(z)},\qquad
 A(x)=c+xB(x^2),\qquad p=1+\lambda Q_n.
\]
\begin{thm}\label{t:snf}
For $n\ge1$, $\det H_{2n}(A)=(-1)^n\det H_n(f)^2$.
If $M$ is invertible, then
\begin{equation}\label{eq:snf}
 H_{2n+1}(A)\eqv \Id_{2n}\oplus[c p^2],\qquad
 \det H_{2n+1}(A)=(-1)^n c\det(M)^2p^2 .
\end{equation}
The odd-size formulas extend to $n=0$ with $Q_0=0$.
\end{thm}
\begin{proof}
Let $T$ be lower triangular Toeplitz with first column the first $n$
coefficients of $L(z)=(1-\lambda zf(z))^{-1}$. Then $\det T=1$ and
\begin{equation}\label{eq:toeplitz}
 v_n(B)=Tv,\quad H_n(B)=TH_n(f)T\tr,\quad
 M_n(B)=T(M+\lambda vv\tr)T\tr.
\end{equation}
Indeed the bivariate generating functions of the infinite arrays $H$ and
$M$ are $(zf(z)-yf(y))/(z-y)$ and $(f(z)-f(y))/(z-y)$ respectively.
Replacing $f$ by $B$ multiplies the
first by $L(z)L(y)$. For the second, first add $\lambda f(z)f(y)$, then
multiply by $L(z)L(y)$. Comparing coefficients proves \eqref{eq:toeplitz}.

Parity ordering as in \eqref{eq:parity} gives both determinant identities,
using $\det(M+\lambda vv\tr)=\det(M)p$. In odd size, order the indices as
$0$, positive evens, odds. Cancel the $T$ factors on both sides to obtain
\[
 \block{c&0&v\tr\\0&0&C\\v&C&0},\qquad C=M+\lambda vv\tr .
\]
Swap the last two block rows and multiply each by $M^{-1}$ on the left.
Write $u=M^{-1}v$ and take $P=M^{-1}[v\ e_2\ \cdots\ e_n]$, invertible
since $v_1=1$ in one-based coordinates. Conjugate by $\diag(1,P,P)$.
Now $P^{-1}u=e_1$, and $v\tr P$ starts with $Q_n$. In each large block,
rows $2$ through $n$ are coordinate rows. Clearing their columns leaves
\[
 \block{c&0&Q_n\\1&p&0\\0&0&p}
 \eqv [1]\oplus\block{-cp&Q_n\\0&p}
 \eqv \Id_2\oplus[cp^2].
\]
For the last step subtract $\lambda$ times the first row of the two-by-two
block from the second, using $p-\lambda Q_n=1$. Clear that pivot and adjust
a sign. This requires no division by $c$ or $p$.
\end{proof}
\noindent\textit{Proof of Theorem~\ref{t:main}.}
Take $K=\ZZ$, $f=r$, $c=\lambda=1$. Both $H_n(r)$ and $M_n(r)$ have
unit determinant by Lemma~\ref{l:corner} and \eqref{eq:split}. Substitute
\eqref{eq:q} in \eqref{eq:snf}. The displayed diagonal is already in Smith
form. \hfill$\square$

\medskip
\noindent\textbf{A singular specialization.}
Take $f=r$, $c=1$ and $\lambda=-1$ over $\ZZ$. The last Smith factor
in odd size is $(1-g(n))^2$. It vanishes precisely when $n=2^k-1$
for some $k\ge1$, since a positive integer with a single binary run has
only ones. At each such size the integer kernel has rank one, and the
cokernel is infinite cyclic.
\newpage
\sect{Reconstructing a series from the scalar data}
The formula for $Q_n$ has a converse. Consider the class $\A$ of formal
series $f=1+zV(z^2)$ over $K$ for which every $M_n(f)$ is invertible.
The assumption on the even coefficients fixes one of the two new moments
at each step.

\begin{thm}\label{t:inverse}
The map $f\mapsto (Q_n(f))_{n\ge0}$ is a bijection from $\A$ to sequences
$(q_n)_{n\ge0}$ in $K$ with $q_0=0$ and all differences $q_{n+1}-q_n$
units. In particular, for any units $w_0,w_1,\ldots$ the unique preimage of
\[
 q_n=\sum_{j\in\G(n)}w_j
\]
is the series $R$ with $a_0=1$ and $a_{j+1}=a_j^2/w_j$.
\end{thm}
\begin{proof}
For any $f=1+zV(z^2)$, parity ordering gives
$M_{2s}(f)=H_s(V)\oplus M_s(V)$ up to simultaneous permutation.
For $M_{2s-1}(f)$ the blocks are $H_s(V)$ and $M_{s-1}(V)$.
Hence invertibility of $M_n(f)$ implies that $\det H_{n+1}(f)$ is a
unit by \eqref{eq:parity}, which uses only the form $1+zV(z^2)$.

Suppose the coefficients through $f_{2n}$ are fixed, beginning with $f_0=1$.
Write $t=(f_{n+1},\ldots,f_{2n})\tr$, $v=v_n(f)$, $M=M_n(f)$, and
\[
 M_{n+1}(f)=\block{M&t\\t\tr&f_{2n+1}},\quad
 d=f_{2n+1}-t\tr M^{-1}t,\quad e=f_n-v\tr M^{-1}t .
\]
Move the first row of $H_{n+1}(f)$ to the bottom to see that
$\det H_{n+1}(f)=(-1)^n\det(M)e$. Thus $e$ is a known unit.
The larger shifted matrix is invertible precisely when $d$ is a unit.
Eliminating $t$ from that matrix and applying the same change of
coordinates to $(v\tr,f_n)\tr$ gives
\begin{equation}\label{eq:step}
 Q_{n+1}(f)-Q_n(f)=e^2/d .
\end{equation}
For $n=0$ the empty products give $e=1$ and $d=f_1$.
Thus all steps are units. Conversely, for any prescribed unit step $\delta$
there is just one choice
\[
 f_{2n+1}=t\tr M^{-1}t+e^2/\delta,\qquad f_{2n+2}=0 .
\]
It keeps $M_{n+1}$ invertible and realizes the step. Induction proves the
bijection. The final assertion follows by constructing $R$ as stated and
applying \eqref{eq:q}.
\end{proof}

\noindent\textbf{Reading the data from determinants.}
For $\lambda$ an indeterminate, put $B_\lambda=f/(1-\lambda z f)$.
Equations \eqref{eq:toeplitz} and the rank-one determinant formula give
\[
 \frac{\det M_n(B_\lambda)}{\det M_n(f)}=1+\lambda Q_n(f).
\]
Thus the ratios at $\lambda=1$ already determine every series in $\A$.
For example, the two sequences $q_n=n$ and $q'_n=-n-2$ for $n>0$
over $\mathbb Q$, both starting at zero, have identical squared ratios
$(1+q_n)^2=(1+q'_n)^2$ but give distinct series.

\newpage
\sect{Continued fractions and the same Gray steps}
Write $S(s_0,s_1,\ldots)=1/(1-s_0z/(1-s_1z/(\cdots)))$.
For the weighted series $R$, put $\Delta_i=Q_{i+1}(R)-Q_i(R)$.
If $i+1=2^j(2k+1)$ then adding one flips precisely the binary digits
$0$ through $j$, so that only Gray digit $j$ changes. Its old value is
$k\bmod 2$. Therefore $\Delta_i=(-1)^k w_j$.

\begin{cor}\label{c:fold}
One has $R=S(d_0,-d_0,d_1,-d_1,\ldots)$ with
$d_i=(-1)^i/\Delta_i$.
\end{cor}
\begin{proof}
This is the weighted folding expansion of Bacher \cite[Thm.~1.1]{Bacher}
with $x_\ell=za_\ell/a_{\ell-1}^2$ in his plus-sign convention.
We give a direct check of the indexing. For $h\ge0$ let
\[
 R^{(h)}=\sum_{\ell\ge0}(a_{h+\ell}/a_h)z^{2^\ell-1},\qquad
 d_i^{(h)}=(-1)^{i+k}\frac{a_h a_{h+j+1}}{a_{h+j}^2},
 \qquad i+1=2^j(2k+1).
\]
Here $d_{2i}^{(h)}=(-1)^i a_{h+1}/a_h$ and
$-d_{2i}^{(h)}d_{2i+1}^{(h)}=d_i^{(h+1)}$ by substitution.
Let $S_i$ be the paired fraction at level $h$ starting with
$d_i^{(h)},-d_i^{(h)}$. Suppress the superscript on $d$ temporarily.
Combining that pair gives
\[
 S_i=1+d_i z T_i,\qquad T_i=\frac{1}{1+d_id_{i+1}z^2 T_{i+1}}.
\]
Thus $T_0$ is the next level's paired fraction at $z^2$. Writing
$L_h=S_0$ at level $h$ gives
\[
 L_h(z)=1+(a_{h+1}/a_h)zL_{h+1}(z^2).
\]
The family $R^{(h)}$ obeys the same equations. Each iteration determines
more coefficients, giving equality in $K[[z]]$. At $h=0$ this is the claim.
\end{proof}

\noindent\textbf{Barry's Conjecture 18.}
Take $a_1=c$ and $a_j=b$ for $j\ge2$, with $b,c$ units. Write
$\epsilon_k=2P(k)-1$ for \oeis{A014577} in sign form, so
$\epsilon_{2k}=(-1)^k$ and $\epsilon_{2k+1}=\epsilon_k$.
Evaluating the corollary at $i=4k,\ldots,4k+3$ gives
\[
 (s_{8k},\ldots,s_{8k+7})=(c,-c,-t_k,t_k,-c,c,-u_k,u_k),
 \qquad t_k=(-1)^k b/c^2,\quad u_k=\epsilon_k/b .
\]
Indeed $i+1=4(k+1)$ in the last pair, so the odd part of $k+1$
determines its sign. This proves the four residue-class formulas of
\cite[pp.~10--11]{Barry}. An earlier online argument for that specialization
was posted by Patel \cite{Patel}.

\medskip
\noindent\textbf{Reproducibility and use of AI.}
The appendix checks both series directly. The proofs are independent of
these finite checks. The project was initiated by \textbf{boring}.
OpenAI Codex selected the problem, searched the literature, developed
the arguments, and wrote the manuscript and verification code.
No independent human verification is claimed.

\newpage
\section*{\color{ink}Appendix. A reproducible finite check}
The following Python code uses SymPy to expand the two rational expressions
with a truncated Rueppel series. It checks the counterexample, both lists
on page 9 of \cite{Barry}, and the Smith form at each size from 1 through 21.
The expected values use binary runs directly. The code does not use
the inverse formula or the matrix reduction in the proofs.

For a determinant of size $21$ the largest subscript is $40$. The next
omitted term of $r(x^2)$ after $x^{30}$ is $x^{62}$, so omitting it
cannot affect these tests. The expressions are expanded at zero, where
their denominators are units.

\begingroup\small
\begin{verbatim}
from sympy import Matrix, ZZ, series, symbols
from sympy.matrices.normalforms import smith_normal_form

x = symbols("x")
r = sum(x**(2*(2**j - 1)) for j in range(5))
den = 1 - x**2*r
printed = (1 - (x**2 - x)*r*(x - x**2))/den
corrected = (1 - (x**2 - x)*r)/den

def coeffs(f, size):
    poly = series(f, x, 0, size).removeO().expand()
    return [poly.coeff(x, j) for j in range(size)]

def hankel(a, m):
    return Matrix(m, m, lambda i, j: a[i+j])

assert hankel(coeffs(printed, 5), 3).det() == -2
a = coeffs(corrected, 41)
assert a[:21] == [1,1,0,2,0,3,0,6,0,10,0,18,0,31,0,56,0,98,0,174,0]
out = []
for m in range(1, 22):
    n = m // 2
    bits = bin(n)[2:] if n else ""
    runs = sum(c != d for c, d in zip(bits, "0" + bits))
    last = (1 + runs)**2 if m % 2 else 1
    H = hankel(a, m)
    out.append(H.det(method="bareiss"))
    assert out[-1] == (-1)**n * last
    D = smith_normal_form(H, domain=ZZ)
    assert [abs(D[i,i]) for i in range(m)] == [1]*(m-1) + [last]
assert out == [1,-1,-4,1,9,-1,-4,1,9,-1,-16,1,9,-1,-4,1,9,-1,-16,1,25]
print("All 21 sizes passed.")
\end{verbatim}
\endgroup
The check was run with Python 3.14.7 and SymPy 1.14.0, with assertions
enabled. The second list above uses $h_0,\ldots,h_{20}$.

\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\bibitem{AHS} J.-P. Allouche, G.-N. Han and J. Shallit,
\emph{On some conjectures of P. Barry}, \arx{2006.08909v2} (2020).
\bibitem{Bacher} R. Bacher, \emph{Paperfolding and Catalan numbers},
\arx{math/0406340} (2004).
\bibitem{Barry} P. Barry, \emph{Conjectures and results on some generalized Rueppel sequences},
\arx{2107.00442v2} (2021).
\bibitem{Cigler} J. Cigler, \emph{A curious class of Hankel determinants},
\arx{1803.05164} (2018).
\bibitem{Patel} S. Patel, \emph{Proof of the generalized Rueppel Stieltjes-parameter conjecture},
\href{https://mathdb.com/p/w7cb7895b15e/the-stieltjes-parameter-formula-for-generalized-rueppel-sequ}{MathDB, community solution} (2026).
\end{thebibliography}
\endgroup
\end{document}